\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=23mm,vmargin=23mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage{tikz}
\definecolor{ink}{HTML}{175568}
\definecolor{accent}{HTML}{AE522A}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Grid minors and the arithmetic complexity of spanning trees and effective resistances},pdfauthor={Yilin Liu},pdfkeywords={arithmetic circuits, spanning trees, effective resistance, grid minors, nested dissection}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\F}{\mathbb F}
\newcommand{\K}{\mathbb K}
\newcommand{\br}{\underline{\mathrm R}}
\newcommand{\MM}{\mathsf M}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\title{Grid minors and the arithmetic complexity of\\spanning trees and effective resistances}
\author{Yilin Liu}
\date{23 December 2026}
\makeatletter
\def\@maketitle{\begin{center}\vspace*{-.65em}%
  {\LARGE\@title\par}\vskip .48em
  {\large\@author\par}\vskip .15em
  {\small\@date\par}\end{center}\vspace{-.55em}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
Let $\Pi_p(G)$ be the maximum of $\sum_i k_i^p$ over vertex-disjoint
square grid minors of sides $k_i$, allowing singletons. On each
connected planar graph the weighted spanning-tree polynomial requires
$\Omega(\Pi_{9/4}(G))$ nonscalar operations and admits circuits of
size $O_\varepsilon(\Pi_{9/4+\varepsilon}(G))$. This gives exponent
$9/8$ on square grids. In characteristic zero the same bounds hold
for all edge effective resistances together, the Kirchhoff index alone
and the sum of resistances from any fixed vertex. The tree bounds hold
outside characteristic two and for directed trees over every field.
All results extend to every fixed proper minor-closed class. A single
signed network realizes independent dense matrices on the grids.
For the upper bound we balance both the interior and the boundary
in nested dissection.
\end{abstract}

\section{The result}

Fix a connected simple graph $G$ on $N\ge4$ vertices. A model of a
$k$ by $k$ grid consists of disjoint connected vertex sets, one per
grid vertex, with edges between sets for adjacent vertices. Define
\[
 \Pi_p(G)=\max\left\{\sum_i k_i^p:
  \text{the grid models of sides }k_i\text{ are pairwise vertex-disjoint in }G\right\}.
\]
A single vertex counts as a grid of side one. In particular,
$N\le\Pi_p(G)\le N^{p/2}$ for $p\ge2$.

Give the edges independent weights $w_e$. Write $\tau=\sum_T\prod_{e\in T}w_e$
for the spanning-tree polynomial and $S=(\partial_e\tau/\tau)_e$.
In the directed version replace each edge by two independently weighted
arcs and take trees directed towards a specified root. For undirected
networks write $R_{uv}$ for the effective resistance, with weights
interpreted as conductances. Then $S_{uv}=R_{uv}$ on edges.

We use formal arithmetic circuits over $\F$, with binary addition,
subtraction, multiplication and division. A divisor must be a nonzero
rational function. We count products of two nonconstants and divisions
by nonconstants for lower bounds, and all gates for upper bounds.
The graph is fixed and only its weights are inputs.

\begin{theorem}\label{th:main}
Let $\omega=9/4$. Each task below requires $\Omega(\Pi_\omega(G))$
counted gates. For fixed $H$ and $\eps>0$, each admits circuits of total
size $O_{H,\F,\eps}(\Pi_{\omega+\eps}(G))$ on $H$-minor-free graphs.
\begin{itemize}
\setlength{\itemsep}{2pt}
\item Compute $\tau$ or the whole vector $S$, over any field in the
directed case and over any field of characteristic different from two
in the undirected case.
\item In characteristic zero, compute any one of
\[
  \sum_{u<v}R_{uv},\qquad \sum_{v\ne r}R_{rv},\qquad
  \sum_{uv\in E(G)}R_{uv},\qquad (R_{rv})_{v\ne r}
\]
for any fixed vertex $r$. The bounds also hold after multiplying any
of the three sums by $\tau$.
\end{itemize}
\end{theorem}

The first sum is the Kirchhoff index. For an $L$ by $M$ grid,
$2\le M\le L$, the bounds are
\[
       \Omega(LM^{5/4})\qquad\text{and}\qquad
       O_{\F,\eps}(LM^{5/4+\eps}).
\]
Indeed the rectangle contains $\lfloor L/M\rfloor$ disjoint squares
of side $M$. Conversely, in a grid model of side $k$ each union of a
row and a column projects onto an interval of columns of the rectangle.
These intervals intersect pairwise, so some column meets all such
unions. It must hit every model row or every model column. Hence
$k\le M$ and $\Pi_p(G)=\Theta_p(LM^{p-1})$ for $p\ge2$.
The square grid has exponent $9/8$.

For any $G$ with largest grid side $g$, we have
$\Pi_{\omega+\eps}(G)\le g^\eps\Pi_\omega(G)$. In particular the bounds
are linear on bounded-treewidth families.

\paragraph{More general resistance sums.}
Let $J$ be any connected graph on the same vertices, with fixed positive
rational weights $a_{uv}$, or positive real weights over $\mathbb R$.
Put
\[
              A_J=\sum_{uv\in E(J)} a_{uv}R_{uv},\qquad
              F_J=\tau A_J.
\]
The lower bound in characteristic zero holds for both quantities,
uniformly in $J$. The upper bound holds if the grounded Laplacian of
$J$ is a sum of a matrix supported on the diagonal and the edges of
$G$ and a matrix of bounded rank, with constants allowed to depend
on this rank bound. The unit complete graph gives $NI-\one\one^{\mathsf T}$
and a unit star grounded at its centre gives $I$.

\paragraph{Context.}
Pei~\cite{Pei} proved the same rectangular bounds for the zero-field
Ising polynomial in characteristic zero and a related lower bound for
planar perfect matchings. We use the same idea of testing matrix
multiplication in a cubic term. Here a signed Laplacian makes the
test work simultaneously on arbitrary disjoint grid minors, including
for a single scalar resistance sum. For the converse we refine nested
dissection~\cite{LRT} using the linear grid-minor theorem of Demaine
and Hajiaghayi~\cite{DH}. For matrix multiplication we use
the exponent and a direct-sum bound~\cite{AVZ,OpenAI}.

\section{Two algebraic observations}

\paragraph{Tree and forest identities.}
Ground a vertex $r$, the prescribed root in the directed case. The
reduced row Laplacian $Q$ is the sum of $w_{uv}e_u(e_u-e_v)^{\mathsf T}$
over arcs, where $e_r=0$. Equal opposite weights represent an
undirected edge. Expanding $\det Q$ by multilinearity in the rows
chooses one outgoing arc at each nonroot vertex. A cycle gives
dependent rows and every rooted tree gives determinant one after
ordering by distance to the root. Hence $\tau=\det Q$.

In the symmetric case write $b_{uv}=e_u-e_v$. The voltage drop for
unit current from $u$ to $v$ is $R_{uv}=b_{uv}^{\mathsf T}Q^{-1}b_{uv}$.
Differentiating the determinant gives the stated identity for $S$ and,
with $B$ the grounded Laplacian of $J$,
\begin{equation}\label{eq:trace}
 A_J=\tr(BQ^{-1}),\qquad F_J=[z]\det(Q+zB).
\end{equation}
A tree using one edge of $J$ leaves a spanning two-forest of $G$
when that edge is removed. Thus $F_J$ counts each such forest with
its edge product times the weight in $J$ of the cut between its two
components.

\paragraph{A circuit test.}
Work over the algebraic closure $\K$ of $\F$. Write $[ABC]$ for
the component linear in each of three variable groups, and similarly
for $[AB]$. A trilinear form or a vector of bilinear forms gives a
three-way tensor. Its border rank $\br$ is the least $q$ for which
it lies in the Zariski closure of tensors of rank at most $q$.

\begin{lemma}\label{lem:test}
After an affine substitution into a circuit with $s$ counted gates,
a scalar output $f$ and a vector of outputs $h$ satisfy
\[
                \br([ABC]f)\le 6s,\qquad
                \br([AB]h)\le 2s
\]
whenever the original outputs are regular at the image of the origin.
The bounds persist under constant linear maps of the outputs and
coefficientwise limits of these tensors.
\end{lemma}
\begin{proof}
First choose a translation at which every gate is regular and every
divisor nonzero. Use subscripts for homogeneous parts. Record the
quadratic $a_1b_1$ at a counted product $g=ab$ and $b_1g_1$ at a
counted quotient $g=a/b$. Every quadratic part lies in the span of
the recorded products, and every cubic part is a linear combination
of them with linear forms as coefficients. This follows by
multiplication of series, using for division
\[
 b_0g_2=a_2-b_2g_0-b_1g_1,\qquad
 b_0g_3=a_3-b_3g_0-b_2g_1-b_1g_2.
\]
Each triple product contributes at most six simple tensors. For vector
outputs each recorded product contributes at most two, with its output
coefficients as third factor. The good translations form a dense open
set. Taylor coefficients are regular wherever the outputs are regular,
so closedness gives the result.
\end{proof}

Let $\MM_m$ be the tensor of $\tr(ABC)$ on three square matrices of
order $m$. We use
\begin{equation}\label{eq:rank}
              \br\left(\bigoplus_i\MM_{m_i}\right)\ge\sum_i m_i^\omega .
\end{equation}
The spectral point in \cite[Corollary~11.1]{OpenAI} is additive on
direct sums, multiplicative on tensor products, bounded by rank and
takes value $m^\omega$ on $\MM_m$. It is also bounded by border rank.
Indeed if $T$ has border rank $q$, then $T^{\otimes j}$ belongs to
the span of $j$th powers of tensors of rank at most $q$, by closedness
of the inverse image of that span. In fixed ambient dimension $D$ the
span has dimension at most $\binom{j+D-1}{D-1}$ by monomial expansion.
Apply the point to the resulting rank bound
$\binom{j+D-1}{D-1}q^j$ and take $j$th roots.

\section{One network for all the grid minors}\label{sec:network}

We describe a specialization common to the determinant, its logarithmic
derivatives and the inverse. Limits mean evaluation of rational functions
at a removable singularity.

\begin{lemma}[Compression]\label{lem:comp}
Let $P$ be symmetric, let the columns of $V$ be a basis of its kernel
and put $D=V^{\mathsf T}QV$ for an arbitrary matrix $Q$. For
$Q_t=t^{-1}P+Q$ and invertible $D$,
\[
 \lim_{t\to0} t^{\operatorname{rank}P}\det Q_t=c\det D,\qquad
 \lim_{t\to0} Q_t^{-1}=VD^{-1}V^{\mathsf T},
\]
where $c\ne0$ is independent of $Q$.
\end{lemma}
\begin{proof}
Complete $V$ to a basis $[V\ W]$ and change basis by congruence.
The lower right block is $t^{-1}W^{\mathsf T}(P+tQ)W$, with
$W^{\mathsf T}PW$ invertible since $V$ spans the radical. Its inverse
vanishes at zero, so the Schur complement tends to $D$. Both formulas
follow by block elimination. This also proves joint regularity in
$t$ and the entries of $Q$ wherever $D$ is invertible.
\end{proof}

For a forest of unit edges the kernel of its grounded Laplacian
consists of potentials constant on each component and zero on the
grounded one, by removing leaves. Thus the lemma contracts any forest,
with $V$ copying each potential to its component. Deletions simply
set weights to zero. We use symmetric weights for these operations
even in the directed case.

\paragraph{Preparing the squares.}
Fix a packing of grids of sides $k_i$ larger than an absolute constant.
Contract a tree in each branch set. Absorb every unused vertex into
one of these sets along a forest, for example by decreasing distance
to their union. Keep the grid edges and a tree of links joining the
squares, deleting other edges. Root this tree at the square containing
the image of $r$. Mark that image and, in every other square, the
endpoint of its link to its parent.

In each square keep a corner subsquare of side $3n_i$, with
$n_i=\lfloor k_i/6\rfloor$, avoiding the mark. Contract the connected
complement to one vertex and then contract one edge from it to a
corner of the subsquare. Rotate this corner to the top left.
The contracted edges form a forest. Links to children
may occur anywhere.

\paragraph{A crossing on nine vertices.}
Tile a square of side $3n$ by $n^2$ disjoint cells of side three.
The four side midpoints of a cell are $W,N,E,S$. In each off-diagonal
cell give the four spokes from the centre nonzero weights $a_i$ with
$s=\sum_i a_i\ne0$. For adjacent terminals $i,j$ give the two edges
via their common corner weights
\[
           h_{ij}/\theta,\quad h_{ij}/(1-\theta),
           \qquad h_{ij}=-a_i a_j/s,\quad \theta\ne0,1 .
\]
Order the northwest pair from $W$ to $N$. The corner eliminates to
conductance $h_{ij}$. Eliminating the centre adds $a_i a_j/s$
between every two terminals. Thus only the two opposite connections
remain, both nonzero. Over $\K$ the choices exist in every characteristic.
In characteristic zero we use spokes of weight $4$ and rim edges of
weight $-2$, giving unit connections.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \draw[ink,thick] (-1,-1) rectangle (1,1) (-1,0)--(1,0) (0,-1)--(0,1);
 \draw[accent,line width=1.6pt] (-1,0)--(-1,1);
 \foreach \i in {-1,0,1} \foreach \j in {-1,0,1}
   \fill[ink] (\i,\j) circle (1.55pt);
 \node[left] at (-1,0) {$W$};
 \node[above] at (0,1) {$N$};
 \node[right] at (1,0) {$E$};
 \node[below] at (0,-1) {$S$};
 \node[above left] at (-1,1) {$z$};
 \draw[->,gray!85!black] (1.68,0)--(3.1,0);
 \begin{scope}[shift={(4.75,0)}]
  \draw[ink,thick] (0,-1)--(0,1);
  \draw[ink,thick,preaction={draw=white,line width=4pt}] (-1,0)--(1,0);
  \foreach \i/\j in {-1/0,0/1,1/0,0/-1} \fill[ink] (\i,\j) circle (1.55pt);
  \node[left] at (-1,0) {$u_i$}; \node[right] at (1,0) {$u_i$};
  \node[above] at (0,1) {$u_j$}; \node[below] at (0,-1) {$u_j$};
 \end{scope}
 \draw[->,gray!85!black] (6.45,0)--(7.8,0);
 \begin{scope}[shift={(8.8,0.93)}]
  \foreach \i in {0,1,2,3}{
     \draw[ink,thick] (.62*\i,.25)--(.62*\i,-2.11);
     \node[above] at (.62*\i,.2) {$u_{\i}$};}
  \foreach \i in {0,1,2,3}{
     \draw[ink,thick,preaction={draw=white,line width=3pt}] (-.25,-.62*\i)--(2.11,-.62*\i);
     \node[left] at (-.2,-.62*\i) {$u_{\i}$};
     \fill[accent] (.62*\i,-.62*\i) circle (2.4pt);}
 \end{scope}
\end{tikzpicture}
\caption{The marked edge $Wz$ will carry the perturbation. In the
unperturbed array only diagonal cells join rows to columns.}
\label{fig:cross}
\end{figure}

In each diagonal cell retain a unit spanning tree. Between neighbouring
cells join facing terminals by one unit edge. Keep the links between
squares at unit weight. This defines a symmetric grounded Laplacian $P$.
We apply Lemma~\ref{lem:comp} once more, now to $t^{-1}P+Q$ with
a perturbation $Q$ specified below.

\paragraph{Reading the kernel.}
Every link has zero current in a kernel vector, by summing the
Laplacian equations on the side away from the root. Within each
square, after eliminating the corners and centres of the off-diagonal
cells, the remaining graph is a forest. Its horizontal and vertical
paths are joined in pairs by the diagonal trees. Potentials are
constant on each of these $n$ trees, and extend uniquely to the
eliminated vertices. Index rows and columns from zero. Write their
potentials as $\eta+u_i$ with $u_0=0$ (Figure~\ref{fig:cross}). The offset $\eta$ at the mark
is zero in the root square, and in each child it is the potential at
the parent endpoint of the link. Thus it depends only on ancestor
variables. The $n_i-1$ free coordinates in each square give a kernel
basis $V=[V_1\ \cdots\ V_b]$, rational in characteristic zero.

In cell $(i,j)$ let $z$ be the northwest corner. Its potential is
$(1-\theta)$ times that of $W$ plus $\theta$ times that of $N$. Hence
\[
 V^{\mathsf T}e_W=\lambda+e_i,\qquad
 V^{\mathsf T}(e_W-e_z)=\theta(e_i-e_j),
\]
where $\lambda$ represents $\eta$ on the ancestor coordinates,
$e_i,e_j$ are local unit vectors and $e_0=0$.
Adding $x_{ij}/\theta^2$ on the undirected edge $Wz$ for $i<j$
contributes $x_{ij}(e_i-e_j)(e_i-e_j)^{\mathsf T}$ to $V^{\mathsf T}QV$.
For directed trees add $x_{ij}/\theta$ on $W\to z$ for $i\ne0$,
$j\ne i$. This gives $x_{ij}(\lambda+e_i)(e_i-e_j)^{\mathsf T}$,
so the compression is block upper triangular with parents first.

In either case each diagonal block is the reduced Laplacian of a
complete graph. To realize a matrix $D_i$ set the weights between
nonzero indices to the negatives of its off-diagonal entries and
the weights to index zero to its row sums. Thus the $D_i$ range
independently over arbitrary matrices in the directed case and
symmetric matrices in the undirected case. In particular the latter
compression is block diagonal.

\paragraph{The two limits.}
Let $V_i$ now include the copying map from the first compression.
With scalar normalizations of the determinant independent of the
$D_i$, we have obtained
\begin{equation}\label{eq:limits}
  \tau\ \longrightarrow\ c\prod_i\det D_i,\qquad
  Q_{\rm original}^{-1}\ \longrightarrow\
         \sum_i V_iD_i^{-1}V_i^{\mathsf T}
         \quad\text{in the undirected case},
\end{equation}
where the determinant formula holds in both cases and $c\ne0$. Take the
forest limit first. At generic nonzero parameters the edge substitutions
are affine and the determinant at the chosen base point is nonzero.
By Lemma~\ref{lem:comp}, near invertible $D_i$ both limits commute with
taking Taylor coefficients. Thus Lemma~\ref{lem:test} applies before
specializing and closedness carries the bounds through both limits.

\section{Lower bounds}\label{sec:lower}

In square $i$ take $m_i=\lfloor(n_i-1)/3\rfloor$ and three independent
matrices $A_i,B_i,C_i$ of order $m_i$. Suppressing the index, put
\[
   X=\begin{pmatrix}0&A&0\\0&0&B\\C&0&0\end{pmatrix},
   \qquad Y=\begin{cases}
     X &\text{for directed trees},\\
     X+X^{\mathsf T}&\text{for undirected trees}.
   \end{cases}
\]
Pad $Y$ by zeros to order $n_i-1$. Write $\delta=1$ in the directed
case and $\delta=2$ otherwise. The determinant of $I+Y$ has no linear
part and
\begin{equation}\label{eq:triangle}
             [ABC]\det(I+Y)=\delta\tr(ABC).
\end{equation}
Indeed three selected entries must form a triangle, and the reverse
orientation is available exactly in the symmetric case.

\paragraph{Trees and edge queries.}
Take $D_i=I+Y_i$. By~\eqref{eq:limits} and~\eqref{eq:triangle}
the mixed cubic of the normalized tree polynomial tends to
$c\delta\sum_i\tr(A_iB_iC_i)$. For the vector $S$ write the edge
substitution as $w=p+\Lambda u$, with $u$ listing all matrix entries.
The chain rule gives
\[
       \Lambda^{\mathsf T}S(p+\Lambda u)
         =\frac{\nabla_u\tau(p+\Lambda u)}{\tau(p+\Lambda u)} .
\]
Scalar normalization cancels. Take the coordinates for the $C_i$,
set all $C_i=0$, and extract $[AB]$. The limit is the list
$\big(\delta(A_iB_i)^{\mathsf T}\big)_i$, since the limiting
determinant has nonzero constant term and no linear part.
In both tests the tensor is a nonzero multiple of the direct sum
in~\eqref{eq:rank}. Lemma~\ref{lem:test} gives
$6s\ge\sum_i m_i^\omega$.

\paragraph{Scalar queries.}
Write $B_J$ for the matrix $B$ in~\eqref{eq:trace}. Each
$V_i^{\mathsf T}B_JV_i$ is positive definite, by connectivity and the
independence of the columns of $V_i$. For rational weights this
proves nonsingularity over every characteristic-zero field. Over
$\K$ factor this matrix as $U_iU_i^{\mathsf T}$ and now use
$D_i=U_i(I+Y_i)U_i^{\mathsf T}$. By~\eqref{eq:limits},
\[
 A_J\ \longrightarrow\ \sum_i\tr((I+Y_i)^{-1}),\qquad
 \tau\ \longrightarrow\ c'\prod_i\det(I+Y_i)
\]
with $c'\ne0$. The inverse trace has no linear part. Its mixed cubic
is $-6\tr(ABC)$ from $-\tr(Y^3)$, with three starting blocks and
two orientations. Put $d=\sum_i(n_i-1)$. The limiting mixed cubic
of $F_J$ is therefore
\[
                    c'(2d-6)\sum_i\tr(A_iB_iC_i).
\]
For a nonempty packing of sufficiently large squares, $d>3$.
This proves the same lower bound for $A_J$ and $F_J$. Taking a
star for $J$ also bounds the vector of resistances from its centre,
since summation uses no counted gates.

\paragraph{The linear term.}
Retain a spanning tree, oriented towards the root when appropriate.
Put $l=N-1$ and give its edges weights $t_i$. The four outputs
$\tau$, the retained entries of $S$, $A_J$ and $F_J$ specialize to
\[
       \prod_i t_i,\qquad (1/t_i)_i,\qquad
       \sum_i c_i/t_i,\qquad \sum_i c_i\prod_{j\ne i}t_j ,
\]
where $c_i>0$ is the query cut weight. At $t_i=1+x_i+y_i$ the mixed
quadratic of the product has matrix $\one\one^{\mathsf T}-I$ of rank
at least $l-1$. For the last output use $t_i=c_i(1+x_i+y_i)$ to
obtain the same matrix times $(l-2)\prod_i c_i$. The original substitution
gives mixed matrix $2\diag(c_i)$ for the resistance sum. Finally the vector $(1/t_i)_i$ has
$l$ independent quadratic parts $x_i^2$ at $t_i=1+x_i$, even in
characteristic two. The common quadratic span in Lemma~\ref{lem:test}
bounds their dimension by $s$, also a closed condition by minors.
Thus every task costs $\Omega(N)$. Small grids contribute only
$O(N)$ to a packing and $m_i=\Omega(k_i)$ on the others, completing
the lower bounds.

\section{Nested dissection and grid packings}\label{sec:upper}

Fix a graph $H$ excluded as a minor. For nonempty $I\subseteq V(G)$
let $g(I)$ be the largest grid side in $G[I]$. The linear grid-minor
theorem~\cite{DH} gives $\operatorname{tw}(G[I])+1=O_H(g(I))$.
We give the cost analysis since a bound in terms of the largest grid
alone can overestimate the work on an individual graph.

\paragraph{The recursion.}
A node has a nonempty interior $I$ and a disjoint boundary $B$
containing its outside neighbours in the sparsity graph. Start with
all ungrounded vertices and empty boundary. Put $b=|B|$ and
$t=1+\operatorname{tw}(G[I\cup B])$. There is a set $S$ of at most
$2t$ vertices such that each component after its removal contains
at most half of $I$ and at most half of $B$. Indeed, take a tree
decomposition of bag size $t$ and assign each vertex to one bag
containing it. Take the union of two centroid bags, one for each
weight. The bags meeting a connected set avoiding the chosen bag form a
connected subtree in one branch.

Partition the components into at most four groups, each containing
at most two thirds of either set. For each weight separately split
into two groups. Isolate a component of weight at least one third
if one exists, or accumulate until reaching one third, taking
all if necessary. Intersect the two partitions. Recurse on each
nonempty group interior $I_j$ with boundary consisting of its old
boundary vertices and all of $S$. Thus
\begin{equation}\label{eq:shrink}
 |I_j|\le 2|I|/3,\qquad
 b_j\le 2b/3+2t,\qquad \sum_j b_j\le b+8t.
\end{equation}

Each child returns its pivot determinant product and its Schur
update on the boundary. Add these updates on $B\cup S$, eliminate
$S\cap I$ and return the resulting update on $B$. Each original
matrix entry is introduced when its first endpoint is eliminated.
No edge joins different child interiors. For $p=\omega+\eps/2$ the
local work is $O_{\F,\eps}((b+t)^p)$ by fast matrix multiplication
and recursive block inversion~\cite{AVZ,OpenAI}. All principal
minors of the reduced Laplacian are nonzero. Identifying the complement
of the chosen vertices to a root gives the corresponding forest
enumerator, with distinct monomials and at least one forest. Ratios of
principal minors justify every pivot, including the recursive ones.

\paragraph{The boundary estimate.}
We claim that the total work is $O(\sum_I g(I)^p)$, with one term
per recursion node. If $b$ is larger than a sufficiently large
constant times $t$, then~\eqref{eq:shrink} gives
\[
       \sum_j b_j^p\le (2b/3+2t)^{p-1}(b+8t)\le \rho b^p
\]
for a fixed $\rho<1$. Otherwise $b=O(t)$ and $t=O_H(g(I))$.
To see the latter, take a grid model of side $k=\Omega_H(t)$ in
$G[I\cup B]$. At most $b=O_H(k)$ grid vertices have branch sets
meeting $B$. Divide the grid into $a^2$ squares of side
$\lfloor k/a\rfloor$ for a sufficiently large fixed $a$, ignoring
any remainder. Some square has at most $b/a^2$ marked vertices.
Discard rows and columns through these marks. The untouched rows and
columns give a subdivided grid of side $\Omega_H(k)$ entirely in
$I$. Bounded $k$ is immediate.

Thus in both cases $\sum_j b_j^p\le\rho b^p+O(g(I)^p)$ and
$t^p=O(b^p+g(I)^p)$. Summing over the recursion proves the claim.

\paragraph{Summation by size.}
Group the nodes by $u\le |I|<2u$ for dyadic $u$. At a given scale
the interiors form at most two disjoint families by~\eqref{eq:shrink},
since two descents reduce size by a factor at most $4/9$. For
$g=g(I)$ we have
\[
           g^p\le \sqrt u+u^{-\eps/(4p)}g^{\omega+\eps},
\]
by splitting at $g=u^{1/(2p)}$. The work at this scale is therefore
$O(N/\sqrt u+u^{-\eps/(4p)}\Pi_{\omega+\eps}(G))$. Both geometric
series converge and $\Pi_{\omega+\eps}(G)\ge N$.

\paragraph{The outputs.}
The pivot product gives $\tau$. Reverse differentiation~\cite{BS}
gives all partial derivatives at constant-factor overhead. Division
by $\tau$ gives $S$. Forming $Q$ and handling the edge outputs costs
$O(N+|E(G)|)$, already covered by counting entries at their elimination
nodes and the edges incident to the ground.

To compute $A_J$, write $B_J$ as a matrix $B_0$ supported on the
diagonal and the edges, plus a bounded sum of terms $uv^{\mathsf T}$.
The first part contributes the linear
coefficient of $\det(Q+zB_0)/\det Q$. Work modulo $z^2$, since all
pivots have invertible constant terms. Each rank-one term contributes
$v^{\mathsf T}Q^{-1}u$, obtained by bordering $Q$ with column $u$,
row $v^{\mathsf T}$ and a zero corner. The last pivot is its negative.
Keeping one extra vertex to the end increases each boundary by one.

\paragraph{Simultaneous outputs.}
Two more tasks admit the same bounds. First, the diagonal
of $K=Q^{-1}$ gives $(R_{rv})_{v\ne r}$ in the undirected case.
Obtain it by differentiating $\det(Q+\diag(y))$ at zero and dividing
by $\tau$. Differentiating $v^{\mathsf T}K\one$ in $v$ gives $K\one$.
Extend $K$ by a zero row and column at $r$. This gives all vertex
sums at once, since
\[
               \sum_u R_{uv}=N K_{vv}+\tr K-2(K\one)_v.
\]

Second, let $L$ be the full row Laplacian. Adding a sink and arcs
$v\to\mathrm{sink}$ of weights $y_v$ shows that $Z(y)=\det(L+\diag(y))$
enumerates rooted spanning forests with a factor $y_v$ per root.
Eliminate as before, multiplying by the last pivot without inverting
it. All earlier pivots remain invertible at zero. Differentiation
gives $\nabla Z(0)$, the tree polynomials for all roots simultaneously,
also in the directed case. Both this vector and $Z$ inherit the tree
lower bound, since setting $y_r=1$ and all other $y_v=0$ gives
the tree polynomial rooted at $r$. The free diagonal also makes $Z$
an invertible linear reparametrization of the generic determinant
with sparsity pattern $G$, symmetric in the undirected case.

\paragraph{Positive inputs.}
Over the reals the lower bounds hold on positive weights, since
equality on an open box implies rational identity. They also hold in
worst-case expected cost for measurable real arithmetic algorithms
with comparisons that return the exact answer with probability at
least $2/3$ on each input. Fix the random tape. Each finite path
using fewer counted gates than the lower bound can be correct only
on a null set, and there are countably many paths. Integrating over
a box and then over tapes proves the claim.

\paragraph{Acknowledgment.}
OpenAI's GPT-6.3 Astra assisted with the research and writing.

\end{document}